\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xurl}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\B}{\overline{\mathbb B}^{\,5}}
\newcommand{\I}{\operatorname{int}}
\newcommand{\Par}{\operatorname{Par}}
\newcommand{\id}[1]{\nolinkurl{#1}}
\newcommand{\low}[1]{\left\lVert #1\right\rVert_1}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\title{The Boundary of the Hexanacci Rauzy Tile Is Not a Four-Sphere}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\hypersetup{pdftitle={The Boundary of the Hexanacci Rauzy Tile Is Not a Four-Sphere},
  pdfauthor={Chunqing Liu and Chuyu Liu}}
\begin{document}
\maketitle
\begin{abstract}
The boundary of the classical Hexanacci central Rauzy tile is not
homeomorphic to \(S^4\). At an explicit boundary point, two separated
parts of the tile's interior and the exterior all accumulate. An exact
integer certificate shows that the point has just two infinite addresses
and that the corresponding depth-six cylinders cannot be joined near the
point inside the tile's interior. We use the naturality of Čech--Alexander
duality to show that the boundary has no four-dimensional manifold chart
there, without assuming local flatness. The same witness rules out a
closed five-ball neighborhood in the tile by invariance of domain.
Lean~4.36.0 verifies the non-spherical boundary conclusion by a
separate integral-homology argument, as well as the original local
separation and non-ball conclusion.
\end{abstract}


\smallskip
The classical Tetranacci central tile is a closed three-ball~\cite{Tet}.
In the next order, the Pentanacci tile is not a closed four-ball~\cite{Pent}.
Here we treat the Hexanacci tile. The interior-chain argument follows the
Pentanacci construction but uses a new explicit point and its own integer
certificate. The point of the boundary argument is that the two interior
parts and the exterior stay separated when neighborhoods are enlarged inside
a fixed neighborhood. The non-ball assertion alone does not prove this
boundary conclusion.

\section{The original tile and the witness}
The classical substitution is
\[
1\mapsto 12,\quad 2\mapsto13,\quad 3\mapsto14,\quad
4\mapsto15,\quad5\mapsto16,\quad6\mapsto1.
\]
Let \(u=\lim_m\sigma^m(1)\) and let \(\Par\) denote the column vector of
letter counts. Set \(\sum_{i=1}^6\rho^i=1\), where \(1/2<\rho<1\), and put
\[
 \beta=\rho^{-1},\quad r=(\rho,\ldots,\rho^6),\quad
 E=\{c\in\R^6:\textstyle\sum_i c_i=0\},\qquad
 Pc=c-(\textstyle\sum_i c_i)r.
\]
In the usual central Rauzy tile construction~\cite{Rauzy,ST} the tile is
the closure of the projected prefixes. Here we work with this literal
closure and the following point:
\begin{equation}\label{eq:tile}
\begin{gathered}
 K=\overline{\{P\Par(u_{<n}):n\ge0\}},\\
 b=(-6453,-3253,-1638,-828,-418,-213),\qquad x=\tfrac15Pb .
\end{gathered}
\end{equation}

\begin{thm}\label{thm:main}
The point \(x\) belongs to \(\partial K\). There is an open neighborhood
\(N\) of \(x\) in \(E\) such that \(U\cap\I K\) is disconnected for every
open \(U\) with \(x\in U\subseteq N\). No subset of \(K\) containing a
relative neighborhood of \(x\) in \(K\) is homeomorphic to \(\B\).
In particular \(K\not\cong\B\).
\end{thm}

\begin{thm}\label{thm:boundary}
The ambient boundary \(\partial K\) is not homeomorphic to \(S^4\).
More precisely, no relative open neighborhood of the marked point \(x\)
in \(\partial K\) is homeomorphic to an open subset of \(\R^4\).
\end{thm}

Write \(M c=(\sum_i c_i,c_1,\ldots,c_5)\), \(HP=PM\), and \(v=Pe_1\).
The characteristic polynomial is \(F_0(X)=X^6-X^5-\cdots-X-1\).
Since \((X-1)F_0(X)=X^6(X-2)+1\), Rouché's theorem on
\(|X|=R\) for \(R>1\) just above \(1\) encloses six roots, one of them
the extraneous root \(1\). The latter is the only possible root of the
product on \(|X|=1\), as \(|X-2|=1\) there forces \(X=1\). Thus the five
roots other than \(\beta\) contract. Also \(M\) is unimodular, so \(H\) is
invertible and \(|\det H|=\rho\). The row
\(\ell_i=\sum_{j=1}^{7-i}\rho^j\) satisfies \(\ell M=\beta\ell\) and
\(\ell e_1=1\).

A legal binary stream \(a\) has no six consecutive ones. Its address is
\(\pi(a)=\sum_{j\ge0}a_jH^jv\); write \(K_w\) for the addresses beginning
with the finite word \(w\). At each substitution level, the first
position of the image resets the letter to \(1\) and contributes zero
to the next prefix count \(M c\), whereas the second increments the
letter and contributes \(e_1\). Hence the positions in \(\sigma^m(1)\)
give precisely the legal length-\(m\) digit words, read from the bottom
level back to the top. Padding by zeros, compactness of the space of
legal streams and uniform convergence give \(K=\{\pi(a):a\text{ legal}\}\).

\section{Exhausting all addresses of the marked point}

\paragraph{A bounded integer orbit.}
For a legal \(a\), set \(Z_0=b\) and
\(Z_{t+1}=M^{-1}(Z_t-5a_te_1)\). The projected difference between \(x\)
and the first \(t\) digits is \(H^t PZ_t/5\). A bounded orbit therefore
gives \(\pi(a)=x\). Conversely, if \(\pi(a)=x\), then \(PZ_t\) is five
times the address of the remaining tail and is bounded. The coordinate
\(\ell Z_t\) is bounded as well, since
\(\ell Z_{t+1}=\rho(\ell Z_t-5a_t)\). These two coordinates control the
entire orbit because \(P\) has one-dimensional kernel along \(r\) and
\(\ell r\ne0\).

Write \(Z_t=(z_t,\ldots,z_{t+5})\), let \(D\) denote forward shift, and
set \(F=1-D-\cdots-D^6\). For \(t\ge0\), \((Fz)_t=5a_t\).
Extend \(z\) by zero to negative indices. On all of \(\Z\) the forcing
is then bounded in absolute value by
\(L=\max(5,6\max_i|b_i|)=38718\).

\paragraph{A uniform cap from one dominant coefficient.}
The integer vector \(Q\) in the companion \id{certificate.json} satisfies
the following exact convolution checks:
\[
  R=262144D^{192}-QF,\qquad
  \low R=80,\qquad \low Q=560364.
\]
Here \(\|\cdot\|_1\) is the sum of absolute coefficients. At an index
attaining \(T=\max_{t\in\Z}|z_t|\) for a bounded integer orbit the
identity gives \((262144-80)T\le560364\,L\). In particular
\[
                      |z_t|\le B=82790 .
\]
The certificate gives the coefficients of \(Q\), not eigenvalue
approximations; the bound follows just by convolution and the strict
gap \(262144-80\).

\paragraph{Five necessary integer tests.}
For a row \(g=(g_1,\ldots,g_6)\), eliminate its first coordinate by
\[
 (g z)_t=g_1(Fz)_t+
          (g_2+g_1,\ldots,g_6+g_1,g_1)\cdot Z_{t+1}.
\]
At each of \(k\) repetitions, add the negative and positive parts of
the first coefficient respectively to \(L_g\) and \(U_g\); let \(T_g\)
be the absolute row sum of the remaining row. Then
\(5L_g-BT_g\le g\cdot Z_t\le5U_g+BT_g\) for \(t\ge0\).
The five rows are \(g=(\sum_i U_i)m-(m\cdot U)(1,\ldots,1)\),
with the fixed integer vector \(U\) in the certificate and the following masks:
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
 & \multicolumn{6}{c}{Mask \(m\)} & \(k\)\\
\midrule
 1&1&0&0&0&0&$-1$&144\\
 2&0&0&0&0&1&$-1$&216\\
 3&1&1&0&0&0&$-1$&144\\
 4&1&0&0&0&0&0&144\\
 5&1&$-1$&0&0&0&0&144\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Exhaustive finite calculation.}
Starting at \((b,0)\), store the residual vector and the terminal run of
ones. Try both digits by the orbit recurrence, discard an illegal run or
a failed row test, and merge equal states. The independent integer replay
gives \(36\) reachable states. Repeated deletion of states without an
outgoing edge leaves \(35\). Only the initial state admits both digits and
it is never revisited. The two infinite paths are
\begin{equation}\label{eq:addresses}
 \mathtt{00111011100010(001110)^\omega},
 \qquad
 \mathtt{1110000011100110(001110)^\omega}.
\end{equation}
Any address follows the graph, by the bounds above, and any infinite graph
path is legal and has a bounded orbit. Thus the list is exact at all depths.
In particular only \(A=K_{\mathtt{001110}}\) and \(B'=K_{\mathtt{111000}}\)
at depth six contain \(x\). We now explain why this is a topological cut,
rather than merely a pair of representations.

\section{Why short steps control the actual interior}

Consider the integer strip \(\Lambda=\{z\in\Z^6:0\le\ell z<1\}\).
Its parent and its inverse branches are
\[
 p(z)=Mz-\lfloor\beta\ell z\rfloor e_1,\qquad
 F_d(z)=M^{-1}(z+de_1),\qquad d=0,1.
\]
Only children lying in \(\Lambda\) are allowed. The strip height of a
child is \(\rho(\ell z+d)\); a zero resets this height below \(\rho\), and
six successive ones force it to reach \(1\). Thus paths from \(0\) read
precisely the legal streams. For \(z\in\Lambda\) let \(T_z\) be \(Pz\) plus
the address values of its allowed inverse paths. The set of paths is
compact and \(T_z\subset Pz+K\); the zero path is allowed. In particular
\(T_0=K\), and \(H^mT_z\subseteq T_{p^m(z)}\), with the inclusion in
the cylinder determined by the parent digits.

\paragraph{The strip cover.}
The points \(P\Lambda\) are relatively dense: round
coordinates \(2,\ldots,6\) of a target point and then choose the first
integer coordinate to put the height in \([0,1)\), using
\(\ell_1=1\). This changes the target by a bounded amount.
Approximate \(H^{-m}y\) this way by \(Pz_m\) and use
\(H^m Pz_m\in T_{p^m(z_m)}\). The ancestors \(p^m(z_m)\) range over a
finite set, because their projections are bounded by
\(T_z\subset Pz+K\) and their strip heights are bounded. A subsequence
and closedness of \(T_z\) give \(E=\bigcup_z T_z\). This family is
locally finite by the same two bounds. Baire's theorem gives a tile
with interior and hence \(\I K\ne\varnothing\).
In any cylinder, follow an address for a longer prefix and then append
a zero; every legal continuation is then possible. This puts a shrinking
affine copy of \(K\) in the cylinder near the given point. In particular
both the cylinders and each \(T_z\) are closures of their interiors.

\paragraph{No strip overlap can reach the interior.}
Every parent orbit visits finitely many sites, since \(Pp(z)=HPz-dv\) with \(d\in\{0,1\}\)
and the strip height stays bounded. Write \(s=\sum_i c_i\) and \(u=c_1\).
For \(J(c)=\sum_i c_i^2-s^2\) one has
\[
                   J(F_d c)-J(c)=2(u-s)(u-s+d)\ge0 .
\]
Along successive parents \(J\) therefore stabilizes. Equality implies
\(s=u\) or \(s=u+d\); the child's sum is \(u+d\), so the sums along the
eventual parent orbit are nonincreasing and stabilize at an integer \(s_*\).
Eventually all coordinates are in \(\{s_*-1,s_*\}\), by the shift in \(M\).
If \(s_*\le0\), the nonnegative strip height forces all to be zero.
If \(s_*\ge1\), all are nonnegative, and \(\ell_1=1\), \(\ell c<1\) force
the first coordinate to be zero at each sufficiently late step.
The shift then forces all coordinates to vanish. Thus every parent
orbit reaches \(0\).

Partition \(K\) by the position of the first zero. These six affine
copies of \(K\) have volume factors \(\rho,\ldots,\rho^6\), summing to
one, so they overlap only in sets of measure zero. Iterating the
partition gives null intersections for distinct equal-depth cylinders.
Two distinct strip sites reach \(0\) under a common number of parents
with different digit words. Applying the corresponding power of \(H\)
therefore gives a null intersection for their strip tiles as well.
Because each \(T_z\) is the closure of its interior, no \(T_z\) with
\(z\ne0\) can meet \(\I K\).

\paragraph{Short-step chains.}
Put \(\nu(c)=\sum_i(c_i)_+-(\sum_i c_i)_+\).
If \(c\) is a difference between parents, the difference between their
children is \(F_\delta c\), \(\delta\in\{-1,0,1\}\). The change in \(\nu\) is
\[
    \nu(F_\delta c)-\nu(c)
       =(2u-s+\delta)_+ + s_+-u_+-(u+\delta)_+\ge0.
\]
Indeed the two pairs have the same sum, and the integer pair
\((u,u+\delta)\) minimizes the sum of positive parts since its entries
differ by at most one. Thus passing to parents preserves shortness
\(\nu\le1\).

If two depth-\(h\) cylinders contain \(y\in\I K\), follow their addresses
to depth \(h+m\). Join the two resulting strip sites by rounding the last
five coordinates along their straight segment, changing one coordinate
per step, and lift to the strip by the first coordinate. Each step is
short: a unit change of another coordinate changes the lift by at most
one. The rounding stays uniformly close to the segment. After application
of \(H^{h+m}P\), the path thus converges uniformly to \(y\), since each
endpoint differs from \(y\) by a bounded tail times \(H^{h+m}\).
Pass each site through \(m\) parents. For large \(m\) all their depth-\(h\)
tiles contain \(y\), by local finiteness and closedness; their \(h\)-th
ancestors must be \(0\) since \(y\in\I K\). The successive depth-\(h\)
sites are still short, giving a chain of actual cylinders containing \(y\).
This is the geometric input, not a conclusion about a finite
approximation of the tile.

\section{The depth-six cut and its topological consequence}

For a word \(w\) let \(c(w)\) be its strip site obtained by starting at
\(0\) and reading its children in order. The two words from
\eqref{eq:addresses} give
\begin{equation}\label{eq:carry}
 c(\mathtt{001110})-c(\mathtt{111000})=(-1,0,1,1,0,-1),
 \qquad \nu\bigl(c(\mathtt{001110})-c(\mathtt{111000})\bigr)=2 .
\end{equation}
For the simultaneous prefixes of lengths \(0,\ldots,6\) the values of
\(\nu\) are \(0,0,0,1,1,1,2\); the first strict obstruction occurs at
depth six. This computation is a six-dimensional integer recurrence.

Choose an open \(N\ni x\) avoiding all other depth-six cylinders;
there are finitely many and they are closed. A point of
\(A\cap B'\cap N\cap\I K\) would have a short-step chain using only
\(A\) and \(B'\), contradictory to \eqref{eq:carry}. In particular
\(x\notin\I K\), so \(x\in\partial K\). Both \(\I A\) and \(\I B'\)
accumulate at \(x\) because the cylinders are closures of their interiors.
For any open \(U\) with \(x\in U\subseteq N\), intersecting with \(A\) and
\(B'\) gives a separation of \(U\cap\I K\) into two nonempty relatively
closed sets. This is local and does not assert that the whole tile is
disconnected.

If \(e:\B\to S\subseteq K\) were a homeomorphism and \(S\) contained a
relative neighborhood of \(x\), choose a small open ball \(D_0\) about
\(e^{-1}(x)\) with \(e(D_0\cap\B)\subseteq N\).
The image \(V=e(D_0\cap\I\B)\) is connected, since its domain is convex,
and is open in \(E\) by invariance of domain~\cite{Brouwer}. Thus
\(V\subset N\cap\I K\). Its closure contains \(e(D_0\cap\B)\), which
contains a relative neighborhood of \(x\) in \(K\). The two open
interiors \(\I A,\I B'\) accumulate at \(x\), so \(V\) meets each of
them: a point of either interior sufficiently near \(x\) lies in
\(\overline V\), and that interior is open. This contradicts the
separation. Taking \(S=K\) completes the proof of Theorem~\ref{thm:main}.

\section{The boundary obstruction}\label{sec:boundary}

\begin{lem}\label{lem:persistent}
Let \(F\subset\R^{d+1}\) be compact, with \(d\ge2\), and let \(x\in F\).
Suppose that in some neighborhood \(N\) of \(x\) the complement \(N\setminus
F\) is partitioned into three relatively clopen sets, each with \(x\) in
its closure. Then \(F\) has no open \(d\)-manifold chart at \(x\).
\end{lem}

\begin{proof}
Work over \(\F_2\). For nested open Euclidean balls \(V\subset U\subset N\)
centered at \(x\), the inclusion induces a map
\[
 \widetilde H_0(V\setminus F)\longrightarrow
 \widetilde H_0(U\setminus F)
\]
of rank at least two. Indeed, choose one point from each of the three
parts in \(V\). The map from \(U\setminus F\) to the discrete set of
three labels is continuous. The two differences of point classes, both
taken relative to the third point, have linearly independent images in
the reduced \(H_0\) of that label set.

We compute the same map using Čech cohomology. In the ambient
compactification \(S^{d+1}=\R^{d+1}\cup\{\infty\}\) put
\(C_U=S^{d+1}\setminus U\) and \(X_U=F\cup C_U\); define \(C_V,X_V\)
likewise. Both \(X_U\) and \(X_V\) are compact. Alexander duality for
compact subsets in its Čech version~\cite[Theorem 3.44 and the subsequent
remark]{Hatcher} identifies
\(\widetilde H_0(U\setminus F)\) naturally with
\(\check H^d(X_U)\). Since \(C_U\) is a closed ball, the exact sequence of
the pair and the quotient property of Čech cohomology for compact
pairs give
\[
  \check H^d(X_U)
   \cong \check H^d(X_U,C_U)
   \cong \widetilde{\check H}{}^d(X_U/C_U)
   \cong \widetilde{\check H}{}^d\bigl(F/(F\setminus U)\bigr).
\]
In the last isomorphism the identification of the quotient spaces
restricts to the identity on \(F\cap U\): the complement is collapsed
to the basepoint. The first isomorphism uses \(d\ge2\).
If necessary we take \(U\) small enough that \(F\setminus U\ne\varnothing\);
under the assumed existence of a chart, \(x\) is not isolated in \(F\).
Inclusions \(X_U\subset X_V\) and \(C_U\subset C_V\) thus identify the
original homology map with pullback by the collapse map
\[
 F/(F\setminus U)\longrightarrow F/(F\setminus V).
\]
This direction of the collapse map is essential: reduced homology of
the complements is covariant, while cohomology of the compacta is
contravariant.

If a \(d\)-manifold chart existed at \(x\), choose a relatively open
set \(W\) in \(F\) containing \(x\), homeomorphic to an open Euclidean
\(d\)-ball, and contained in \(F\cap U\). Shrink \(V\) so that
\(F\cap V\subset W\). The collapse map now factors through
\(F/(F\setminus W)\), which is the one-point compactification of \(W\)
and hence homeomorphic to \(S^d\). In degree \(d\) the middle reduced
Čech cohomology group has dimension one. The original map has rank at
most one, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boundary}]
Take \(F=\partial K\) and \(d=4\). The fixed \(N,A,B'\) from the depth-six
cut partition \(N\setminus F\) into
\[
 N\cap\I K\cap A,\qquad N\cap\I K\cap B',
 \qquad N\setminus K.
\]
The first two parts are relatively closed in \(N\cap\I K\) and
complementary there. Since \(K\) is closed, \(N\cap\I K\) and
\(N\setminus K\) are complementary relatively clopen subsets of
\(N\setminus F\). Hence all three parts are relatively clopen. The
interiors of the two cylinders accumulate at \(x\), and the exterior
does so because \(x\in\partial K\). Lemma~\ref{lem:persistent} proves
the assertion. This argument applies even if the boundary embedding
is wild; it uses neither local flatness nor a claim about the number
of global complementary components.
\end{proof}

\section*{Formal verification and reproduction}
The exact target \eqref{eq:tile} is \id{RauzyNonball.standardFixedTile}
at \(6\). The \href{https://github.com/smilexiaoyu/LiuLiuMath-Research/tree/6bb189ad1cb8c2ddc6da0f213b1cf10a94a161cb/works/hexanacci-rauzy-nonball/verification}{fixed Lean 4.36.0 sources}
cover Theorem~\ref{thm:main} and the precise local separation at \(x\).
The separate boundary package, described in the
\href{https://github.com/smilexiaoyu/LiuLiuMath-Research/blob/main/works/hexanacci-rauzy-nonball/verification-boundary/README.md}{boundary verification notes},
works on the same \id{standardFixedTile 6}. Its endpoint
\id{HexanacciBoundary.frontier_not_four_sphere} proves that the
ambient frontier is not homeomorphic to the unit sphere in
\(\mathbb R^5\). A second endpoint,
\id{HexanacciBoundary.frontier_has_point_with_no_four_chart},
gives an existential non-manifold point of this frontier.

The formal boundary proof converts three persistent complementary
branches to an obstruction using integral singular homology and
Mayer--Vietoris. It does not formalize the Čech--Alexander proof in
Section~\ref{sec:boundary}. The assertion at the specific displayed
point \(x\) is proved in that section; the Lean local-chart endpoint
does not name its witness. The boundary source archive is identified
by SHA-256
\id{39ed24fb0fd69e2dbd5abc54df5d795cb943fbcc67735ba336d7de94424035f6}.

\smallskip
\noindent The following names are in \id{RauzyNonball.Hexanacci}:
\begin{center}
\small
\begin{tabular}{@{}p{.40\linewidth}p{.55\linewidth}@{}}\toprule
Result & Lean declaration\\\midrule
Both and only the addresses \eqref{eq:addresses} & \id{exactly_two_addresses}\\
Depth-six columns and carry \eqref{eq:carry} & \id{exact_columns}, \id{carry_vector}\\
Fixed local separation of two sides & \id{witness_separates}\\
Boundary point & \id{witness_mem_frontier}\\
Disconnected local interior & \id{locally_disconnected_interior}\\
No closed five-ball neighborhood & \id{hexanacci_no_ball_neighborhood}\\
Tile not homeomorphic to a closed five-ball & \id{hexanacci_not_closed_five_ball}\\\bottomrule
\end{tabular}
\end{center}
The strip-chain theorem is \id{RauzyNonball.Geometry.original_incidenceWalk}.
In \id{verification/}, \texttt{python3 replay.py} independently regenerates
the finite graph; \texttt{bootstrap.py} checks the Lean proofs with the
pinned dependencies. Both sets of formalized conclusions use only
\id{propext}, \id{Classical.choice}, and \id{Quot.sound}.

\smallskip\noindent\emph{AI use.}
OpenAI's ChatGPT assisted with preparation and checking of the manuscript
and with proof development for the boundary obstruction. The scope of
the Lean verification is stated separately above.

\smallskip\noindent\emph{Licence.}
The manuscript and its LaTeX source are distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The external verification sources retain their separate licenses.


\begin{thebibliography}{9}
\setlength{\itemsep}{0pt}
\bibitem{Tet} Chunqing Liu and Chuyu Liu,
\emph{The Tetranacci Rauzy Tile Is a Closed Three-Ball},
Hexagon, 2026, \href{https://hexagonmath.org/2612.04493v1}{2612.04493v1}.
\bibitem{Pent} Chunqing Liu and Chuyu Liu,
\emph{The Pentanacci Rauzy Tile Is Not a Closed Four-Ball},
Hexagon, 2026, \href{https://hexagonmath.org/2612.04990v1}{2612.04990v1}.
\bibitem{Rauzy} G. Rauzy, \emph{Nombres algébriques et substitutions},
Bull. Soc. Math. France \textbf{110} (1982), 147--178.
\href{https://doi.org/10.24033/bsmf.1957}{doi:10.24033/bsmf.1957}.
\bibitem{ST} A. Siegel and J. M. Thuswaldner,
\emph{Topological properties of Rauzy fractals},
Mém. Soc. Math. Fr. (N.S.) \textbf{118} (2009), 140 pp.
\href{https://doi.org/10.24033/msmf.430}{doi:10.24033/msmf.430}.
\bibitem{Brouwer} L. E. J. Brouwer,
\emph{Beweis der Invarianz des \(n\)-dimensionalen Gebiets},
Math. Ann. \textbf{71} (1911), 305--313.
\href{https://doi.org/10.1007/BF01456846}{doi:10.1007/BF01456846}.
\bibitem{Hatcher} Allen Hatcher, \emph{Algebraic Topology},
Cambridge University Press, 2002, Sect.~3.3.
\href{https://pi.math.cornell.edu/~hatcher/AT/ATpage.html}{Author's electronic edition}.
\end{thebibliography}
\end{document}